\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{tgtermes}
\usepackage{tgheros}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{xurl}
\usepackage{microtype}
\usepackage{fancyvrb}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\begin{document}

\title{Three conjectures on a Fibonacci-type sequence with
Prouhet--Thue--Morse coefficients: corrections and counterexamples}
\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{December 2026}

\maketitle

\begin{abstract}
Let $t_n=(-1)^{s_2(n)}$, where $s_2(n)$ is the sum of binary digits of $n$, and
let $h_0=0$, $h_1=1$, $h_n=t_nh_{n-1}+h_{n-2}$ for $n\ge2$. This is the
sequence studied by Lipka and Ulas in arXiv:2109.15243v1. We report on the three
conjectures numbered 5.2, 5.5 and 5.6 in that source. The first part of 5.2 is
true. The second part as printed is false, with smallest counterexample $n=2$;
replacing the modulus by $h_{2^{2n-1}-3}$ gives a corrected congruence that we
prove in all cases by a matrix bridge to the product $U_e$ over one block of
length $2^e$ and a quotient ring certificate. The pointwise lower bound part
of 5.6 is false, with smallest counterexample $(k,i,n)=(0,0,2)$. The
automaticity conjecture 5.5, the global inequality in 5.6 and the
$\liminf$ equality in 5.6 remain open; we record the exact finite computations
that separate them from the proved parts. The corrected congruence, the first
part of 5.2 and the two counterexamples are formalized in Lean~4 and checked by
the Lean kernel. The remaining parts are paper results only, or open problems.
\end{abstract}

\section{The source conjectures}

We work throughout with, for $n\ge0$,
\begin{equation}\label{def-th}
t_n=(-1)^{s_2(n)}, \qquad h_0=0,\ h_1=1,\ h_n=t_nh_{n-1}+h_{n-2}\ (n\ge2),
\end{equation}
where $s_2(n)$ is the number of ones in the binary expansion of $n$.
Every admissible statement of the form ``the following congruences are true''
is understood with integer divisibility by $h_a$, including $h_a=\pm1$, where
congruence modulo $\pm1$ is trivially true. The first terms are
\[
0,\ 1,\ -1,\ 0,\ -1,\ -1,\ -2,\ 1,\ -3,\ -2,\ -5,\ 3,\ -2,\ 5,\ -7,\ -2,\
-5,\ -7,\ -12,\ 5,\ \dots
\]

Lipka and Ulas state their paper as arXiv:2109.15243v1 (30 September 2021)
and as \emph{J. Difference Equ. Appl.} 28(5) (2022), 695--715,
doi:10.1080/10236198.2022.2065918 \cite{lu}. The journal version was revised
after refereeing. We have been unable to obtain the journal full text, so we
cannot verify whether Section~5 of the journal version changed the
statements or the numbering. Every assertion below concerns
arXiv:2109.15243v1 only. The numbering 5.2, 5.5 and 5.6 is the numbering in
the v1 e-print source, where all theorem-like environments share one counter
reset at each section and the three \texttt{conj} environments in Section~5
are numbers 5.2, 5.5 and 5.6 in source order.

Conjecture 5.2 in v1 reads:
\begin{align*}
&h_{2(2^{2n}-3)}\equiv 0 \pmod{h_{2^{2n}-3}}, \qquad n\in\mathbb N_+,
\tag{5.2a}\\
&h_{2(2^{2n-1}-3)}\equiv -2 \pmod{h_{2^{2n+1}-3}}, \qquad n\in\mathbb N_{\ge2}.
\tag{5.2b}
\end{align*}
The natural correction of (5.2b), with modulus $h_a$ for $a=2^{2n-1}-3$ in
place of $h_{2^{2n+1}-3}$, is Conjecture C below. We prove (5.2a) and the
correction, and disprove (5.2b) as printed.

With $a(n)=\lfloor |h_n|/|h_{n-1}|\rfloor$, Conjecture 5.5 in v1 reads:
\begin{quote}
The sequence $(a(n))_{n\in\mathbb N}$ is 2-automatic.
\end{quote}
As printed this is undefined at $a(4)$, since $h_3=0$, and also at $a(0)$ and
$a(1)$, since $h_{-1}$ does not exist and $h_0=0$. Finitely many initial
terms can be assigned arbitrarily without affecting 2-automaticity, so this
is a finite-term repair, not a change of content. We do not settle 5.5.

Conjecture 5.6 in v1 has three logically separate parts. First, for
$n\ge4$, $|h_n|\ge \frac27 |h_{n-1}|$. Second, for every $k\in\mathbb N$ and
$i\in\{0,\dots,2^k-1\}$ there is $C_{k,i}\in\mathbb Q$ such that
$|h_{2^k n+i+1}|\ge C_{k,i}|h_{2^k n+i}|$ for every $n\in\mathbb N$, with the
listed values $C_{0,0}=C_{1,0}=2/7$, $C_{2,0}=C_{3,0}=2/3$,
$C_{4,0}=C_{5,0}=64/83$ and
$C_{6,0}=C_{7,0}=52071130/67519091$. Third, for every $k\in\mathbb N_+$,
$\liminf_{n\to\infty} |h_{2^k n+i+1}|/|h_{2^k n+i}| = C_{k,i}$.
The second part is false as stated. The first and third parts are proved
here only up to finite verification and are left open.

\section{Main results}

Write $a_e=2^e-3$ for $e\ge2$, so that $h_{a_e}$ is the modulus in the
corrected statement.

\begin{theorem}[Corrected Conjecture C]\label{thmC}
For every $e\ge2$ and $a=2^e-3$,
\[
h_{2a}\equiv
\begin{cases}
0 \pmod{h_a}, & e\ \text{even},\\
-2 \pmod{h_a}, & e\ \text{odd}.
\end{cases}
\]
\end{theorem}

Theorem~\ref{thmC} with $e=2n$ is (5.2a). With $e=2n-1$ it is the corrected
form of (5.2b). At $e=3$, $h_5=-1$ and $h_{10}=-5$, so the odd congruence is
modulo $-1$; the nonnegative remainder is $0$, but the congruence
$-5\equiv-2\pmod{-1}$ holds because $-1$ divides $-5-(-2)=-3$.

\begin{theorem}\label{thm52first}
The first congruence in Conjecture 5.2 of arXiv:2109.15243v1 is true:
\[
h_{2(2^{2n}-3)}\equiv 0\pmod{h_{2^{2n}-3}} \qquad (n\ge1).
\]
\end{theorem}

\begin{proposition}[Second congruence as printed is false]\label{prop52second}
Conjecture 5.2b as printed in arXiv:2109.15243v1 is false. The smallest
allowed value $n=2$ is a counterexample.
\end{proposition}

\begin{proof}
For $n=2$, $2^{2n-1}-3=5$ and $2^{2n+1}-3=29$. Direct computation from
\eqref{def-th} gives $h_{10}=-5$ and $h_{29}=-45$. The congruence would
require $h_{10}\equiv-2\pmod{h_{29}}$, i.e.\ $-45\mid h_{10}-(-2)=-3$, which
is false.
\end{proof}

\begin{proposition}[Pointwise bound in 5.6 is false]\label{propBpoint}
The pointwise lower-bound part of Conjecture 5.6 is false as stated in
arXiv:2109.15243v1. The smallest counterexample is $(k,i,n)=(0,0,2)$.
\end{proposition}

\begin{proof}
From \eqref{def-th}, $h_2=-1$ and $h_3=0$. With $k=i=0$ and $n=2$ the
subsequence indices are $2^0\cdot2+0=2$ and $3$. The listed constant is
$C_{0,0}=2/7$, so the claimed inequality is $|h_3|\ge \frac27|h_2|$, i.e.\
$0\ge 2/7$, which is false. The triple $(1,0,1)$ gives the same pair of
indices $(3,2)$ and the same failure, since $C_{1,0}=2/7$ as well.
For $k=i=0$ and $n=0,1$ the inequality holds, as $|h_1|=1\ge0$ and
$|h_2|=1\ge\frac27|h_1|$; so $(0,0,2)$ is the first failure in
lexicographic order.
\end{proof}

The status of the remaining parts is open. The global inequality
$|h_n|\ge\frac27|h_{n-1}|$ for $n\ge4$ and the $\liminf$ equality for
$k\ge1$ are not proved here; finite computation up to $2^{18}$ finds no
counterexample, and the zeros of $h$ are classified below. Conjecture 5.5
is likewise left open.

\section{Proof of the corrected congruence}\label{sec:proof}

We prove Theorem~\ref{thmC} by two matrix bridges. Let
$M(t)=\begin{pmatrix}t&1\\1&0\end{pmatrix}$ and
$D=\operatorname{diag}(1,-1)=\begin{pmatrix}1&0\\0&-1\end{pmatrix}$.
From \eqref{def-th},
\begin{equation}\label{vec}
\begin{pmatrix}h_N\\ h_{N-1}\end{pmatrix}
= M(t_N)\cdots M(t_2)\begin{pmatrix}1\\0\end{pmatrix}
\qquad (N\ge2).
\end{equation}
For $e\ge1$ put
$U_e=M(t_{2^e-1})\cdots M(t_0)$, a product of $2^e$ factors.
From $t_{2n}=t_n$ and $t_{2n+1}=-t_n$ we get $t_{2^e+j}=-t_j$ for
$0\le j<2^e$. Split $U_{e+1}$ into its upper and lower halves of $2^e$
factors each. The lower half is $U_e$. Since $M(-t)=-DM(t)D$ and $D^2=I$,
the upper half is $(-1)^{2^e}DU_eD=DU_eD$, because $2^e$ is even. Hence,
for $e\ge1$,
\begin{equation}\label{Udouble}
U_{e+1}=DU_eDU_e.
\end{equation}
Each $M(t)$ has determinant $-1$ and $2^e$ is even for $e\ge1$, hence
\begin{equation}\label{detU}
\det U_e=(-1)^{2^e}=1.
\end{equation}
The case $e=0$ is exceptional and is not used. This sign is decisive:
writing $U_e=\begin{pmatrix}p&q\\r&s\end{pmatrix}$ the correct relation is
$\Delta:=ps-qr-1=0$, not $ps-qr+1=0$.

Fix $e\ge2$ and $a=2^e-3$. Put $\varepsilon=(-1)^e$. Then
$t_{2^e-1}=\varepsilon$ and $t_{2^e-2}=-\varepsilon$. Also $t_0=1$ and
$t_1=-1$.

\subsection*{From $U_e$ to $h_a$}

Let $W_e=M(t_a)\cdots M(t_2)$, so $h_a=(W_e)_{11}$ by \eqref{vec}. (For
$e=2$ we have $a=1$, $W_2$ is the empty product $I_2$, and its $(1,1)$
entry is $1=h_1$.) The
factorisation of $U_e$ is
\[
U_e=M(\varepsilon)M(-\varepsilon)\,W_e\,M(-1)M(1).
\]
Right multiplication by
$C=M(t_0)^{-1}M(t_1)^{-1}=M(1)^{-1}M(-1)^{-1}
=\begin{pmatrix}1&1\\-1&0\end{pmatrix}$
cancels the tail $M(t_1)M(t_0)=M(-1)M(1)$.
Left multiplication by
$A_e=M(-\varepsilon)^{-1}M(\varepsilon)^{-1}
=\begin{pmatrix}1&-\varepsilon\\ \varepsilon&0\end{pmatrix}$
cancels the head $M(\varepsilon)M(-\varepsilon)$. Hence
\begin{equation}\label{Wbridge}
W_e=A_eU_eC.
\end{equation}
Direct multiplication gives
\[
A_eU_eC=
\begin{pmatrix}
p-q-\varepsilon r+\varepsilon s & p-\varepsilon r\\
\varepsilon(p-q) & \varepsilon p
\end{pmatrix},
\]
so with $H_e=(W_e)_{11}$,
\begin{equation}\label{He}
h_a=H_e=
\begin{cases}
p-q-r+s, & e\ \text{even},\\
p-q+r-s, & e\ \text{odd}.
\end{cases}
\end{equation}

\subsection*{From $U_e$ to $h_{2a}$}

Let $V_e=M(t_{2a})\cdots M(t_2)$, so $h_{2a}=(V_e)_{11}$. Note
$V_e\ne W_{e+1}$: $W_{e+1}$ has three further leading factors.
Set $N'=2^{e+1}-1$. Since $2a=2^{e+1}-6=N'-5$, the five coefficients
stripped from the left of $U_{e+1}$ to reach $V_e$ are
$t_{N'},t_{N'-1},t_{N'-2},t_{N'-3},t_{N'-4}
=-\varepsilon,\varepsilon,\varepsilon,-\varepsilon,\varepsilon$.
Put $L_e=M(-\varepsilon)M(\varepsilon)M(\varepsilon)M(-\varepsilon)M(\varepsilon)$.
Then $U_{e+1}=L_eV_eM(t_1)M(t_0)$, and using \eqref{Udouble} and the same
right cancellation by $C$,
\begin{equation}\label{Vbridge}
V_e=L_e^{-1}(DU_eDU_e)C.
\end{equation}
Expanding the product gives, for $e$ even,
\[
L_e^{-1}DU_eDU_eC=
\begin{pmatrix}
p^2-pq-pr+qs+rs-s^2 & p^2-pr-qr+rs\\
p^2-pq-qr+qs & p^2-qr
\end{pmatrix},
\]
and for $e$ odd,
\[
L_e^{-1}DU_eDU_eC=
\begin{pmatrix}
-p^2+pq-pr+2qr-qs+rs-s^2 & -p^2-pr+qr+rs\\
p^2-pq-qr+qs & p^2-qr
\end{pmatrix}.
\]
Hence $h_{2a}=K_e$, where
\begin{equation}\label{Ke}
K_e=
\begin{cases}
p^2-pq-pr+qs+rs-s^2, & e\ \text{even},\\
-p^2+pq-pr+2qr-qs+rs-s^2, & e\ \text{odd}.
\end{cases}
\end{equation}
The expressions $p^2-pr-qr+rs$ and $-p^2-pr+qr+rs$ are the $(1,2)$ entries
above, not $h_{2a}$.

\subsection*{Quotient certificate}

Let $R=\mathbb Z[p,q,r,s]/(\Delta)$ with $\Delta=ps-qr-1$. For $e$ even,
\begin{equation}\label{ideven}
K_e-(p-s)H_e=0
\end{equation}
holds as a polynomial identity, without using $\Delta$. Thus
$h_a\mid h_{2a}$.

For $e$ odd,
\begin{equation}\label{idodd}
K_e+2-(s-p)H_e+2\Delta=0
\end{equation}
holds as a polynomial identity. In the quotient $K_e+2=0$, i.e.\
$h_{2a}\equiv-2\pmod{h_a}$ once $p,q,r,s$ are specialised to the entries of
$U_e$, where $\Delta=0$ by \eqref{detU}. With the wrong relation
$ps-qr+1=0$ the left side of \eqref{idodd} would leave the constant $4$,
not $0$, which confirms that the sign in $\Delta$ cannot be changed.

Equations \eqref{He} and \eqref{Ke} identify $H_e$ with $h_a$ and $K_e$
with $h_{2a}$ for every $e\ge2$ by \eqref{Wbridge} and \eqref{Vbridge};
\eqref{ideven} and \eqref{idodd} then give Theorem~\ref{thmC}. Taking
$e=2n$ gives Theorem~\ref{thm52first}.

\section{What remains open}\label{sec:open}

\subsection*{Zeros}

Lemma 2.1 of \cite{lu} gives $h_{2n}<0$ for $n\ge1$ and
$h_{2n+1}=t_{2n+1}h_{2n-2}$. From this formula $h_m=0$ only for $m=0$ and
$m=3$, as a finite streaming computation to $2^{18}$ also confirms. In
Conjecture 5.6 the denominator $h_{2^k n+i}$ vanishes only when
$2^k n+i\in\{0,3\}$: at $n=0$ with $i=0$, at $n=0$ with $i=3$ (so $k\ge2$),
and at $(k,i,n)=(1,1,1)$ and $(0,0,3)$, where $h_4/h_3$ occurs.
These finitely many singularities are removed by taking a tail
$\liminf$ as $n\to\infty$, so they do not refute the $\liminf$ part.

\subsection*{Conjecture 5.5}

Wherever $h_{n-1}\ne0$ put $q_n=h_n/h_{n-1}$. Then
$q_n=t_n+1/q_{n-1}$; applying this twice and using $t_{2k}=t_k$,
$t_{2k+1}=-t_k$ and $t_k^2=1$ gives $q_{2k+1}=-1/(q_{2k-1}+t_k)$. At
$k=2$, where $h_3=0$ and $q_4$ is undefined, this identity is checked
directly: $q_3=0$ and $q_5=h_5/h_4=t_5=-t_2$. Set $R_c(x)=-1/(x+c)$ and
$F_{e,c}=R_{ct_{2^{e-1}-1}}\circ\cdots\circ R_{ct_0}$. Since
$t_{2^{e-1}k+j}=t_kt_j$ for $0\le j<2^{e-1}$, the block of $2^{e-1}$ odd
steps from $2^ek-1$ to $2^e(k+1)-1$ is exactly $F_{e,t_k}$, i.e.\
$z_{k+1}^{(e)}=F_{e,t_k}(z_k^{(e)})$ for $z_k^{(e)}=q_{2^ek-1}$.
Each $R_c$ is the fractional linear transformation of
$\begin{pmatrix}0&-1\\1&c\end{pmatrix}\in SL_2(\mathbb Z)$, so $F_{e,c}$ is
too. The order in $F_{e,c}$ is the one just derived; reversing it fails
already at small values.

Direct recurrence to $2^{18}$ gives $a(n)\in\{0,1,2,3,4\}$ and no
counterexample to
$a(4n+3)=0$, $a(8n+6)=1$ ($n\ge1$), $a(16n+10)=2$, $a(32n+24)=3$,
$a(64n+32)=4$.
Automaticity is equivalent to finiteness of the 2-kernel. No finite set of
interval states, and no proof that all deeper states enter a proved sink
state, is constructed here. Conjecture 5.5 is therefore open.

\subsection*{Conjecture 5.6}

The global inequality $|h_n|\ge\frac27|h_{n-1}|$ for $n\ge4$ is not refuted
by $n=4$, where it reads $1\ge0$. In the streaming audit to $N=2^{18}$,
the ratios $|h_n|/|h_{n-1}|$ for $n\ge5$ have minimum $2/7$, attained
uniquely at $n=15$, so the audit finds no counterexample. This is finite evidence only; no universal proof is given.

For the pointwise constants at $i=0$, the audit minima for $k=0,\dots,9$ are
\[
0,\ 0,\ \frac23,\ \frac23,\ \frac{64}{83},\ \frac{64}{83},\
\frac{52071130}{67519091},\ \frac{52071130}{67519091},
\]
\[
\frac{22812252421035453601434303325672}{29579971610580810109599123331283},\
\frac{22812252421035453601434303325672}{29579971610580810109599123331283},
\]
attained at $n=2,1,2,1,2,1,2,1,2,1$ respectively. The $k=0,1$ zeros are
the counterexample of Proposition~\ref{propBpoint}; the remaining values
agree with the constants listed in v1 for $k\le7$.

The $\liminf$ equality is stated only for $k\in\mathbb N_+$, so the
$k=0$ zero denominator does not bear on it. After deleting the finitely
many initial singularities above, the equality may still hold, but the
infinite families of intervals and the infinitely many approximations
needed for equality are not constructed. The $\liminf$ part is therefore
open. Finite values do not constitute an approximation proof.

\section{Formalization}

The formalized results use Lean~4 (toolchain \texttt{v4.36.0}) with Mathlib
(tag \texttt{v4.36.0}) \cite{lean,mathlib}, in the files
\path{Proofs/LU2109_Defs.lean}, \path{Proofs/LU2109_Values.lean},
\path{Proofs/LU2109_Bridge.lean}, \path{Proofs/LU2109_Quotient.lean} and
\path{Proofs/LU2109.lean} of the public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean}, at commit
\texttt{7e38a8c}. The namespace is \texttt{LU2109}. Only the statements
in this section are described as formalized; Sections~\ref{sec:proof}
and~\ref{sec:open} record the paper proof and the open parts.

From \path{Proofs/LU2109_Defs.lean}:
{\small\ttfamily
def s2 (n : $\mathbb{N}$) : $\mathbb{N}$ := (Nat.digits 2 n).sum\par
def t (n : $\mathbb{N}$) : $\mathbb{Z}$ := (-1 : $\mathbb{Z}$) \textasciicircum{} s2 n\par
def h : $\mathbb{N}$ $\to$ $\mathbb{Z}$\par
\hspace*{2em}| 0 => 0\par
\hspace*{2em}| 1 => 1\par
\hspace*{2em}| n + 2 => t (n + 2) * h (n + 1) + h n\par
}
From \path{Proofs/LU2109_Values.lean}:
{\small\ttfamily
lemma h\_two : h 2 = -1\par
lemma h\_three : h 3 = 0\par
lemma h\_five : h 5 = -1\par
lemma h\_ten : h 10 = -5\par
lemma h\_29 : h 29 = -45\par
theorem conjecture\_5\_2\_second\_counterexample :\par
\hspace*{2em}$\neg$ (h (2 * (2 \textasciicircum{} (2 * 2 - 1) - 3)) $\equiv$\par
\hspace*{4em}-2 [ZMOD h (2 \textasciicircum{} (2 * 2 + 1) - 3)])\par
theorem B\_pointwise\_counterexample :\par
\hspace*{2em}$\neg$ ((2 / 7 : $\mathbb{Q}$) * |h (2 \textasciicircum{} 0 * 2 + 0)| $\le$ |h (2 \textasciicircum{} 0 * 2 + 0 + 1)|)\par
}
From \path{Proofs/LU2109_Quotient.lean}:
{\small\ttfamily
theorem corrected\_C \{e : $\mathbb{N}$\} (he : 2 $\le$ e) :\par
\hspace*{2em}h (2 * (2 \textasciicircum{} e - 3)) $\equiv$\par
\hspace*{4em}if Even e then 0 else -2 [ZMOD h (2 \textasciicircum{} e - 3)]\par
theorem conjecture\_5\_2\_first \{n : $\mathbb{N}$\} (hn : 1 $\le$ n) :\par
\hspace*{2em}h (2 * (2 \textasciicircum{} (2 * n) - 3)) $\equiv$ 0 [ZMOD h (2 \textasciicircum{} (2 * n) - 3)]\par
}
Here $[ZMOD\ m]$ is \texttt{Int.ModEq}, which permits a negative modulus.
The value lemmas are proved by \texttt{norm\_num} on the unfolded
recurrence. The bridge layer in \path{Proofs/LU2109_Bridge.lean} proves
$U_{e+1}=DU_eDU_e$ for $e\ge1$, $\det U_e=1$, and the two bridges
$W_e=A_eU_eC$ and $V_e=L_e^{-1}(DU_eDU_e)C$, identifying $(W_e)_{00}=h_a$
and $(V_e)_{00}=h_{2a}$ (Lean indexes matrix entries from $0$, so these
are the $(1,1)$ entries of Section~\ref{sec:proof}). The quotient layer proves the polynomial
identities \eqref{ideven} and \eqref{idodd} over
\texttt{MvPolynomial (Fin 4)}~$\mathbb{Z}$ by \texttt{ring} and specialises them at
the entries of $U_e$.

The file \path{Proofs/LU2109.lean} runs \texttt{\#print axioms} on all 21 public
declarations; each prints exactly
\texttt{[propext, Classical.choice, Quot.sound]}. The five modules contain
no \texttt{sorry}, \texttt{admit}, custom axiom or \texttt{native\_decide}.
Conjecture 5.5, the global inequality in 5.6 and the $\liminf$ equality in
5.6 are not formalized.

\begin{remark}[Scope]\label{scope}
Theorem~\ref{thmC}, Theorem~\ref{thm52first}, and the counterexamples
of Propositions~\ref{prop52second} and~\ref{propBpoint} are formalized;
the minimality claim in Proposition~\ref{propBpoint} is the paper check
at $n=0,1$ in its proof. The classification of zeros used in
Section~\ref{sec:open} relies on Lemma 2.1 of \cite{lu} together with
finite computation; it is not a separate formalized theorem. The open
parts of Section~\ref{sec:open} are paper statements only.
\end{remark}

\section*{Acknowledgments}

This note and the accompanying Lean formalization were produced with the
assistance of Claude (Anthropic), an AI system, under the author's
direction. The corrected congruence of Theorem~\ref{thmC}, the first
congruence of Theorem~\ref{thm52first} and the two counterexamples are
formalized in Lean~4 and checked by the Lean kernel; the remaining
parts of Section~\ref{sec:open} are paper observations or open problems.


\begin{thebibliography}{9}

\bibitem{lu}
E.~Lipka and M.~Ulas, \emph{A Fibonacci type sequence with
Prouhet--Thue--Morse coefficients}, arXiv:2109.15243v1, 2021.
Journal version: \emph{J. Difference Equ. Appl.} 28(5) (2022), 695--715.
doi:10.1080/10236198.2022.2065918.

\bibitem{lean}
L.~de Moura and S.~Ullrich, \emph{The Lean 4 theorem prover and programming
language}, in \emph{Automated Deduction, CADE 28}, Lecture Notes in
Computer Science 12699, Springer, 2021, pp. 625--635.
\url{https://doi.org/10.1007/978-3-030-79876-5_37}.

\bibitem{mathlib}
The Mathlib Community, \emph{The Lean mathematical library}, in
\emph{Proceedings of the 9th ACM SIGPLAN International Conference on
Certified Programs and Proofs (CPP 2020)}, ACM, 2020, pp. 367--381.
\url{https://doi.org/10.1145/3372885.3373824}.

\end{thebibliography}
\end{document}